\documentclass[11pt]{amsart}

\usepackage[letterpaper,hmargin=0.955in,vmargin=0.865in]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Klat}{K_{\mathrm{lat}}}
\newcommand{\Dlat}{\Delta_{\mathrm{lat}}}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\rk}{rank}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\half}{\tfrac{1}{2}}

\title{Lattice Kissing Numbers and Lattice Packing Density}
\author{Scott Duke Kominers}
\address{Harvard Business School; Department of Economics and Center of
  Mathematical Sciences and Applications, Harvard University; and
  a16z Frontier Research}
\email{kominers@fas.harvard.edu}
\date{December 12, 2026}

\hypersetup{
  pdftitle={Lattice Kissing Numbers and Lattice Packing Density},
  pdfauthor={Scott Duke Kominers}
}

\begin{document}

\begin{abstract}
We show that if the Fourier upper bound for lattice kissing numbers is
sharp in the exponent, then there are lattice packings of density greater
than $2^{-0.74136n}$ in infinitely many dimensions $n$. Meanwhile, if the
maximal lattice packing density is $2^{-n+o(n)}$, then the maximal lattice
kissing number is less than $2^{0.38550n}$ for all sufficiently large $n$.
Thus the Fourier and Minkowski bounds cannot both be sharp in the exponent.
\end{abstract}

\maketitle

In this note we show that a lattice with sufficiently large kissing number
must have a section whose packing density exceeds Minkowski's bound by an
exponential factor---implying that at most one of Minkowski's bound and
the Fourier upper bound for lattice kissing numbers can be sharp in the
exponent.

Let $L$ be a Euclidean lattice of rank $n$ and minimum nonzero length
$\lambda(L)$. In a packing of balls of radius $\lambda(L)/2$ centered at
the points of $L$, the \emph{kissing number} $\tau(L)$ is the number of
other balls touching each ball, and the \emph{packing density} $\Delta(L)$
is the fraction of the span of $L$ covered by the packing. Writing $\omega_n$
for the volume of the closed unit ball $B^n\subset\R^n$ and $\det L$ for the
covolume of $L$ in its span, we have
\[
  \tau(L)=\big|\{x\in L:\norm{x}=\lambda(L)\}\big|,
  \qquad
  \Delta(L)=\frac{\omega_n}{\det L}\left(\frac{\lambda(L)}{2}\right)^n.
\]
We write $\Klat(n)$ and $\Dlat(n)$ for their respective maxima in rank $n$,
and put
\[
  \kappa=\limsup_{n\to\infty}\left(\frac{\log_2\Klat(n)}{n}\right),
  \qquad
  P=\limsup_{n\to\infty}\left(\frac{\log_2\!\bigl(2^n\Dlat(n)\bigr)}{n}\right).
\]
For $n\ge2$, Minkowski's bound~\cite{Min}, a special case of the
Minkowski--Hlawka theorem~\cite{Hla}, gives
$2^n\Dlat(n)\ge2\zeta(n)=2\sum_{j\ge1}j^{-n}$. Thus $P\ge0$, with
equality precisely when Minkowski's bound is sharp in the exponent.

The Cohn--Elkies linear program~\cite[Theorem~3.1]{CE} bounds the density
of arbitrary sphere packings. OpenAI~\cite[Ch.~1, Theorem~1.1]{OAI}
proved that the best bound from this program is
$\bigl(e/(2\pi)\bigr)^{n/2+o(n)}$; in our normalization,
\[
  P\le\alpha:=\half\log_2(2e/\pi)=0.3955994557\ldots.
\]
The auxiliary functions in OpenAI's proof also give the Fourier bound
$\kappa\le\alpha$~\cite[Theorem~1]{K}.

Our first result bounds $\kappa$ in terms of $P$.

\begin{theorem}\label{thm:main}
We have $\displaystyle\kappa<0.38550+\frac{P}{23}$.
Moreover, if $\kappa\ge0.395598$, then $P>0.25864$.
\end{theorem}

Here $P>0.25864$ implies $\Dlat(n)>2^{-0.74136n}$ for infinitely many
$n$. Since $\alpha>0.395598$, we obtain the following corollary.

\begin{corollary}\label{cor:incompatibility}
The Fourier upper bound for lattice kissing numbers and Minkowski's lower
bound for lattice packing density cannot both be sharp in the exponent.
More precisely,
\[
  \kappa=\alpha\ \Longrightarrow\ P>0.25864,
  \qquad
  P=0\ \Longrightarrow\ \kappa<0.38550.
\]
\end{corollary}

A lattice with many shortest vectors can itself be arbitrarily sparse.
For any lattice $M$ and $t>\lambda(M)$, the orthogonal sum
$L=M\oplus t\mathbb{Z}$ has $\tau(L)=\tau(M)$, yet $\Delta(L)\to0$ as
$t\to\infty$. Our next result shows that it suffices to pass to a
\emph{section} $K=L\cap V$, where $V$ is a linear subspace.

\begin{theorem}\label{thm:local}
For all sufficiently large $n$, every lattice $L$ of rank $n$ with
$\tau(L)\ge2^{0.395598n}$ has a section $K$ of rank $k$ with
\[
  k>0.82707n,\qquad \Delta(K)>2^{-0.74136k}.
\]
\end{theorem}

\subsection*{Related work}

Bennett, Golovnev, and Stephens-Davidowitz~\cite[\S I-B, p.~7645]{BGS}
suggested that lattices with large kissing numbers might yield dense
sphere packings but did not establish a general relationship between
kissing numbers and packing density. To our knowledge,
Theorem~\ref{thm:main} is the first to show that a sufficiently large
lattice kissing exponent forces an exponential improvement on
Minkowski's bound.

It remains open whether either $\kappa$ or $P$ is positive. Laarhoven and
the author~\cite[(17)]{LK} proved
$\Klat(n)\ge\exp\bigl((2+o(1))\sqrt n\bigr)$. Bennett, Hhan, Li,
and Stephens-Davidowitz~\cite[Corollary~4.2 and Remark~4.3]{BHLS}
obtained $\Klat(n)\ge2^{\Omega(\sqrt n)}$ using exact locally dense
lattices.

For packing, Klartag~\cite[Theorem~1.1]{Kl} proved $2^n\Dlat(n)\gg n^2$.
Abuya, Gargava, and Zhao~\cite[Theorem~1.1]{AGZ} gained a factor of
$\log\log n$ along an infinite sequence of dimensions, and Gargava,
Gr\"obner, and Simkin~\cite[Theorem~1.1]{GGS} obtained this gain in all
sufficiently large dimensions. Venkatesh~\cite[pp.~1629--1630]{V}
suggests that $2^n\Dlat(n)$ may grow only polynomially, which would give
$P=0$ and then $\kappa<0.38550$ by our
Corollary~\ref{cor:incompatibility}.

The two Fourier upper bounds use different ratios associated with the
same auxiliary functions.%
\footnote{For a radial Schwartz function $f$ on $\R^n$, write $f(r)$ for
  its value at radius $r$ and $\widehat f$ for its Fourier transform with
  kernel $e^{-2\pi i\langle x,\xi\rangle}$. If $\widehat f\ge0$,
  $\widehat f(0)>0$, $f(r)\le0$ for $r\ge1$ and $f(1)<0$, Cohn and
  Elkies~\cite[Theorem~3.1]{CE} bound packing density by
  $2^{-n}\omega_n f(0)/\widehat f(0)$. Afkhami-Jeddi, Cohn, Hartman,
  de Laat, and Tajdini~\cite[Theorem~5.3]{AJ} bound the average number
  of contacts by $f(0)/\bigl(-f(1)\bigr)$, hence also the lattice
  kissing number.}
Afkhami-Jeddi, Cohn, Hartman, de Laat, and
Tajdini~\cite[Conjectures~3.1--3.2 and Table~3]{AJ} conjectured the
packing exponent for the linear program and numerically anticipated the
kissing exponent. With $P\le\alpha$, Theorem~\ref{thm:main} gives only
$\kappa<0.40270$, weaker than the Fourier bound
$\kappa\le\alpha$~\cite[Theorem~1]{K}.

\subsection*{Plan of the proof}

For each lattice point $x$ in a ball centered at $c$, put $y=x-c$. We
count ordered tuples $(y_1,\ldots,y_m)$ of these vectors with prescribed
restrictions on their inner products. Choosing the vectors successively
gives a lower bound. For an upper bound we count the distinct sums
$y_1+\cdots+y_m$ and, for each sum, the tuples giving it. We choose the
restrictions so that fixing the sum confines each successive choice to a
smaller ball.

These smaller balls need not be centered at lattice points. We therefore
let $N(L)$ be the largest number of points of $L$ in a closed ball of
radius $\lambda(L)$ with arbitrary center. The balls of radius
$\lambda(L)/2$ about these points have disjoint interiors and lie in a
ball of radius $3\lambda(L)/2$, so $N(L)\le3^n$. Put
\[
  \nu=\limsup_{n\to\infty}
    \frac{1}{n}\log_2\!\left(\max_{\rk L=n}N(L)\right).
\]
The ball centered at $0$ contains $1+\tau(L)$ points. The average count
over centers in a fundamental domain is
$\omega_n\lambda(L)^n/\det L=2^n\Delta(L)$. Thus
$\max\{\kappa,P\}\le\nu$.

Li and Zong~\cite[\S6, Problem~6.1]{LZ} ask whether
$\max_{\rk L=n}N(L)=1+\Klat(n)$.%
\footnote{Li and Zong write $\tau_2^*(B^n)$ for $\max_{\rk L=n}N(L)$.
  They count in balls of radius $2$ for lattices of minimum at least $2$.
  By scaling we may take the minimum to be $2$.}
An affirmative answer would give $\nu=\kappa$ and hence $P\le\kappa$.
We bound $\nu$ in terms of $P$, proving Theorem~\ref{thm:main} with
$\nu$ in place of $\kappa$ and Theorem~\ref{thm:local} with $N(L)$ in
place of $\tau(L)$.

Section~\ref{sec:mass} uses Gaussian weights to bound the number of
distinct sums in terms of the covolumes of lattice sections. In
Section~\ref{sec:first} we use nearly orthogonal summands to give a
short proof that the Fourier kissing bound and Minkowski's packing bound
cannot both be sharp in the exponent.

For the quantitative bounds we allow positive inner products and give
some summands negative signs. Section~\ref{sec:angles} bounds the number
of tuples with prescribed inner products. Section~\ref{sec:choice} uses
spherical caps to find many such tuples and compares the two counts. In
Section~\ref{sec:proofs} we complete the proofs of
Theorems~\ref{thm:main} and~\ref{thm:local}. Section~\ref{sec:svp}
applies the bound on $\nu$ to the shortest vector problem
(Corollary~\ref{cor:svp}). A Python script described in
Appendix~\ref{sec:checks} verifies the constants.

\section{From section covolumes to lattice point counts}\label{sec:mass}

We scale $L$ so that $\lambda(L)=1$ and work in its span. As $n\to\infty$,
possibly along a subsequence, we call $n^{-1}\log N$ the \emph{rate} of
a count $N$. Here $\log$ is natural and $\log 0=-\infty$.

Dadush and Regev~\cite[Definition~IX.1]{DR} ask how much one must enlarge
a centered ball so that in some section its volume divided by the
section's covolume dominates the original count. Regev and
Stephens-Davidowitz~\cite[(1.1) and Theorems~1.2--1.3]{RS} bound
Gaussian sums in terms of $\eta_{\det}(L)$, the reciprocal of the
minimum of $(\det K)^{1/\rk K}$ over nonzero sublattices $K$ of $L$.

\subsection*{Covolumes and packing density}

To compare $\eta_{\det}(L)$ with the packing exponent, put
\[
  D(L)=\frac{\eta_{\det}(L)^2}{n}
      =\frac{1}{n}\max_{0\ne K\subseteq L}\big\{(\det K)^{-2/\rk K}\big\},
  \qquad
  d_0=\frac{1}{2\pi e}.
\]
For a basis $x_1,\ldots,x_k$ of $K$, the exterior product
$x_1\wedge\cdots\wedge x_k$ has norm $\det K$. By multilinearity it lies
in $\bigwedge^k L$, the lattice generated by the exterior products of
$k$ vectors from a fixed basis of $L$. Discreteness gives a minimum
covolume in each rank. A section realizes $D(L)$ since passing to
$L\cap\operatorname{span}K$ can only decrease the covolume.

For a lattice $K$ of rank $k>0$, put
$d(K)=\lambda(K)^2/\bigl(k(\det K)^{2/k}\bigr)$. Stirling's formula gives
\begin{equation}\label{eq:stirling}
  \bigl(2^k\Delta(K)\bigr)^{2/k}
    =k\omega_k^{2/k}d(K)
    =\bigl(1+o(1)\bigr)\,d(K)/d_0
    \qquad(k\to\infty).
\end{equation}
If $K$ realizes $D(L)$, then $\lambda(K)\ge\lambda(L)=1$, so
\begin{equation}\label{eq:section-covolume}
  D(L)=\frac{k}{n}\,\frac{d(K)}{\lambda(K)^2}
      \le\frac{k}{n}\,d(K).
\end{equation}
By the first equality in~\eqref{eq:stirling} and $\Delta(K)\le1$, we see
that $d(K)$ is bounded in each fixed rank. Thus if $k$ stays bounded,
the right side of~\eqref{eq:section-covolume} tends to $0$. If
$k\to\infty$, \eqref{eq:stirling} and the definition of $P$ give
$d(K)\le d_0\,2^{2P}+o(1)$. Consequently, along any sequence of
increasing rank,
\begin{equation}\label{eq:covolume-limit}
  \limsup D(L)\le d_0\,2^{2P}.
\end{equation}
For Theorem~\ref{thm:local} we use~\eqref{eq:section-covolume} to bound
$k$ and $\Delta(K)$ from below in terms of $D(L)$.

\subsection*{Counting points with a Gaussian}

To count points in the closed ball $B(c,R)$, we weight them by a Gaussian
centered at $c$. Comparing its values in the ball with its boundary value
gives, for $s>0$,
\[
  |L\cap B(c,R)|\le e^{\pi R^2/s^2}\rho_s(L-c),
  \qquad\text{where}\quad
  \rho_s(A)=\sum_{x\in A}e^{-\pi\norm{x}^2/s^2}.
\]
We use $d>0$ for an upper bound on $\limsup D(L)$. For $q,X>0$ write
\[
  F_q(d)=\half\log(d/d_0)-\log\bigl(1-e^{-\pi qd/e}\bigr),
  \qquad
  W_q(X)=\half\bigl(\log(q/X)+X/q-1\bigr).
\]

\begin{lemma}\label{lem:gaussian-count}
Suppose $\limsup D(L)\le d$ along a sequence of increasing rank.
For fixed $X,q>0$, the points of $L$ in a ball of squared radius
$X+o(1)$ have upper limiting rate at most
\[
  \half\log X+F_q(d)+W_q(X),
\]
uniformly in the center.
\end{lemma}

The parameter $q$ controls the Gaussian width. Taking $q=X$ gives
$W_q(X)=0$. In Section~\ref{sec:choice} we fix $q$ as $X$ varies with
the angles, keeping $F_q(d)$ outside the supremum
in~\eqref{eq:comparison}.

\begin{proof}
Call a lattice $\Lambda$ \emph{weakly stable} if every nonzero sublattice
has covolume at least $1$. Letwin, Reis, and
Rothvoss~\cite[Corollary~4.4, (4.6)]{LRR} prove that for such a
lattice of rank $n$,
\[
  \rho_s(\Lambda)\le\bigl(1-e^{-1/(2es^2)}\bigr)^{-n}
  \qquad(s>0).
\]
For counting sums we need the corresponding estimate at large scales,
\begin{equation}\label{eq:stable-gaussian}
  \rho_s(\Lambda)\le s^n\bigl(1-e^{-s^2/(2e)}\bigr)^{-n}.
\end{equation}

We use the duality argument of Regev and
Stephens-Davidowitz~\cite[proof of Theorem~5.2]{RS}. If $\det\Lambda=1$,
the dual lattice
$\Lambda^*=\{y\in\operatorname{span}\Lambda:
\langle y,x\rangle\in\mathbb{Z}\text{ for all }x\in\Lambda\}$ is weakly
stable as well. Indeed, for a subspace $V$ spanned by dual vectors,
$\Lambda^*\cap V$ is dual to the projection of $\Lambda$ onto $V$. That
projection has covolume $1/\det(\Lambda\cap V^\perp)$, so
$\det(\Lambda^*\cap V)=\det(\Lambda\cap V^\perp)\ge1$, with
$\det\{0\}=1$. This suffices since every sublattice has covolume at least
that of the section in its span. Poisson summation gives
$\rho_s(\Lambda)=s^n\rho_{1/s}(\Lambda^*)$, so applying the quoted
estimate to $\Lambda^*$ gives~\eqref{eq:stable-gaussian}.

For the general case we induct on the rank using the product
bound~\cite[Lemma~2.3]{RS}. Contract $\Lambda$ by the factor
$\eta_{\det}(\Lambda)\le1$. This preserves weak stability and can only
increase $\rho_s(\Lambda)$. Since a section attains the minimum defining
$1/\eta_{\det}(\Lambda)$, the contracted lattice, still denoted by
$\Lambda$, has a nonzero section $C$ of covolume $1$. If $C=\Lambda$,
the preceding argument applies. This includes rank $1$.

Otherwise project $\Lambda$ orthogonally onto
$(\operatorname{span}C)^\perp$. Since a basis of the section $C$ extends
to one of $\Lambda$, the image $\Lambda'$ is a lattice. Like $C$, it is
weakly stable, since the full preimage of a sublattice
$H\subseteq\Lambda'$ has covolume $\det C\cdot\det H=\det H$. The fiber
above $y\in\Lambda'$ is $y+c_y+C$ for some
$c_y\in\operatorname{span}C$. Thus
\[
  \rho_s(\Lambda)
    =\sum_{y\in\Lambda'}e^{-\pi\norm{y}^2/s^2}\rho_s(c_y+C)
    \le\rho_s(\Lambda')\rho_s(C).
\]
Translation introduces only phases in the Poisson expansion, whose
coefficients are nonnegative. Since $C$ and $\Lambda'$ have smaller
ranks adding to $n$, multiplying their inductive bounds
gives~\eqref{eq:stable-gaussian}.

Assume $D(L)\le d$, so $\Lambda=\sqrt{nd}\,L$ is weakly stable. After
scaling, the ball about $c$ has squared radius $nd\bigl(X+o(1)\bigr)$.
The Gaussian estimate with $s^2=2\pi qd$ bounds the count by
$e^{n(X+o(1))/(2q)}\rho_s\bigl(\Lambda-\sqrt{nd}\,c\bigr)$. As
translation cannot increase the sum, \eqref{eq:stable-gaussian} bounds
the upper limiting rate by
\[
  \half\log(2\pi qd)-\log\bigl(1-e^{-\pi qd/e}\bigr)+\frac{X}{2q}
    =\half\log X+F_q(d)+W_q(X).
\]
When only $\limsup D(L)\le d$ is known, use $d+\eps$ and let
$\eps\downarrow0$.
\end{proof}

To see why we count sums, consider the case of $P=0$. Taking $d=d_0$
by~\eqref{eq:covolume-limit} and $q=X$ in
Lemma~\ref{lem:gaussian-count} gives the bound
$\half\log X-\log\bigl(1-e^{-X/(2e^2)}\bigr)$. For $X=1$ this exceeds
$\log 2$, well above the rate $\alpha\log 2$ we wish to improve. For a
sum of $m$ nearly orthogonal points in the unit ball we can take $X=m$,
so the bound per summand is only $O\bigl((\log m)/m\bigr)$. It remains
to count the representations of each sum.

\section{A short proof of incompatibility}\label{sec:first}

We first prove the qualitative assertion of
Corollary~\ref{cor:incompatibility}, namely that $P=0$ implies
$\kappa<\alpha$. For this it suffices to count tuples of nearly
orthogonal vectors. Given their sum, we can recover the vectors one at a
time, each from a ball centered at the average of those still unknown.

\subsection*{Finding nearly orthogonal summands}

Fix a sequence of lattices of increasing rank with
$n^{-1}\log N(L)\to\beta>0$. We leave $P$ unrestricted for now, as
Section~\ref{sec:choice} will use the same construction.

If many points lie well to one side of the center of a ball, a smaller
ball captures them. To rule out such concentration, choose a ball
$B(c,s)$ with $s\le1$ maximizing
\[
  e^{-\sqrt n\,s^2}|L\cap B(c,s)|.
\]
A maximum exists by upper semicontinuity, since we may restrict $c$ to a
closed fundamental parallelepiped. Comparing with a unit ball containing
$N(L)$ points gives $|L\cap B(c,s)|\ge e^{-\sqrt n}N(L)$. Thus the
penalty preserves the limiting rate $\beta$, and $s\ge1/2$ eventually by
separation.

Now set $\eta=n^{-1/8}$. Reducing $s^2$ by $\eta^2$ increases the weight
by $e^{\sqrt n\,\eta^2}=e^{n^{1/4}}$. By maximality, every ball of
squared radius $s^2-\eta^2$ therefore contains at most $e^{-n^{1/4}}$
times as many points as $B(c,s)$. Discard the points in the concentric
ball of that radius and translate the rest by $-c$. The resulting set
$Y\subset L-c$ has $|Y|=e^{n(\beta+o(1))}$ and
$\norm{y}^2=s^2+o(1)$ on $Y$. Moreover, uniformly over unit vectors $z$,
\begin{equation}\label{eq:slab}
  \big|\{y\in Y:|\langle y,z\rangle|>\eta\}\big|=o(|Y|).
\end{equation}
Indeed, if $\langle y,z\rangle>\eta$, then
$\norm{y-\eta z}^2\le s^2-\eta^2$. The two balls centered at
$c\pm\eta z$ thus account for all the exceptional points.

\subsection*{Counting the possible values of the sum}

For fixed $m\ge2$ let $\mathcal T_m$ consist of the ordered tuples
$(y_1,\ldots,y_m)\in Y^m$ with
$|\langle y_i,y_j/\norm{y_j}\rangle|\le\eta$ for $j<i$. At each step the
preceding choices exclude only $o(|Y|)$ points by~\eqref{eq:slab}, so
$\mathcal T_m$ has limiting rate $m\beta$.

Put $w_i=y_1+\cdots+y_i$. On $\mathcal T_m$ let $\mathcal W_m$ be the
set of values of $w_m$ and $R_m(w)$ the number of tuples with $w_m=w$.
Then
\[
  |\mathcal T_m|
    =\sum_{w\in\mathcal W_m}R_m(w)
    \le|\mathcal W_m|\max_{w\in\mathcal W_m}R_m(w).
\]
To bound the first factor, note that $w_m\in L-mc$ and, by near
orthogonality, $\norm{w_m}^2=ms^2+o(1)\le m+o(1)$. Translating by
$mc$, we can therefore apply Lemma~\ref{lem:gaussian-count} with $X=m$.

\subsection*{Counting the representations of a fixed value}

For the second factor, fix $w_m=w$ and recover $y_m,y_{m-1},\ldots,y_2$
in that order. When we come to $y_i$, we know the partial sum
$w_i=w-\sum_{j=i+1}^m y_j$ and hence the average $w_i/i$ of the
remaining summands. Since $\langle y_i,w_i\rangle=s^2+o(1)$ and
$\norm{w_i}^2=is^2+o(1)$,
\[
  \left\|y_i-\frac{w_i}{i}\right\|^2
    =\norm{y_i}^2-\frac{2}{i}\langle y_i,w_i\rangle
      +\frac{\norm{w_i}^2}{i^2}
    =s^2\frac{i-1}{i}+o(1).
\]
The choices for $y_i$ therefore lie in a ball of squared radius at most
$(i-1)/i+o(1)$ and are mutually at distance at least $1$. Once $y_i$ is
chosen, $w_{i-1}=w_i-y_i$. The last partial sum $w_1$ determines $y_1$.

For points at mutual distances at least $1$ in a ball of squared radius
$r+o(1)$, $r\ge1/2$, the Kabatiansky--Levenshtein
bound~\cite[Theorem~4, (54)]{KL} gives upper limiting rate at most
\[
  H_{\KL}(r)=(1+h)\log(1+h)-h\log h,
  \qquad
  h=\frac{r}{\sqrt{4r-1}}-\half,
\]
where $0\log 0=0$. Fix $a^2=r+\eps$ with $\eps>0$. Eventually the
points lie in a ball of radius $a$. Recenter it at the origin and lift
$x$ to $\bigl(x,\sqrt{a^2-\norm{x}^2}\bigr)$ on the sphere of radius
$a$ in $\R^{n+1}$. Distances can only increase, so the pairwise cosines
are at most $1-1/(2a^2)$. The spherical code bound at this fixed angle
gives $H_{\KL}(a^2)$. Letting $\eps\downarrow0$ gives the claim,
including $r=1/2$.

For each $i$ this bounds the number of choices of $y_i$ uniformly in
$w_i$. Multiplying the bounds for $i=m,\ldots,2$ gives an upper limiting
rate of at most $\sum_{i=2}^m H_{\KL}\bigl((i-1)/i\bigr)$ for
$\max_{w\in\mathcal W_m}R_m(w)$.

\subsection*{Comparing the two counts}

Suppose now that $P=0$. By~\eqref{eq:covolume-limit} we can take $d=d_0$
in Lemma~\ref{lem:gaussian-count}. Since the limiting rate of
$|\mathcal T_m|$ is $m\beta$, our bounds on the two factors give
\[
  m\beta\le
    \underbrace{\half\log m+F_q(d_0)+W_q(m)}
               _{\text{rate bound for }|\mathcal W_m|}
    +\underbrace{\sum_{i=2}^m H_{\KL}\bigl((i-1)/i\bigr)}
                _{\text{rate bound for }\max_w R_m(w)}.
\]
With $m=35$ and $q=48$, the right side divided by $m\log 2$ is
$0.39551881\ldots$. The accompanying script \texttt{kissing\_bounds.py}
checks this evaluation by interval arithmetic (Appendix~\ref{sec:checks}).
If $\nu>0$, we may choose the sequence so that $\beta=\nu\log 2$. As
$\kappa\le\nu$, we obtain in all cases
\[
  P=0\quad\Longrightarrow\quad\kappa\le\nu<0.39552<\alpha.
\]
Thus the Fourier kissing bound and Minkowski's packing bound cannot both
be sharp in the exponent. Section~\ref{sec:proofs} will give the two
quantitative implications in Corollary~\ref{cor:incompatibility}.

\begin{remark}
Laarhoven~\cite[Theorem~3.1 and Lemma~3.3]{L} also counts short sums.
He assumes that every signed sum of $2,4,\ldots,2m$ distinct vectors
has length greater than $1$. Fixing a sign for each vector, one can then
cancel common terms to see that sums over different $m$-subsets are
separated. Here the lattice separates distinct values of $w_m$, but
several tuples can give the same value. This is why we must bound
$R_m(w)$.
\end{remark}

\section{Counting tuples with prescribed inner products}\label{sec:angles}

For the sharper bounds we allow positive inner products. If
$y_1,\ldots,y_m$ are unit vectors with common pairwise inner product
$t>0$ and $w_i=y_1+\cdots+y_i$, then
\[
  \norm{w_m}^2=m+m(m-1)t,
  \qquad
  \norm{y_i-w_i/i}^2=(1-t)(i-1)/i.
\]
Thus we can apply Lemma~\ref{lem:gaussian-count} at a larger scale and
recover the summands from smaller balls. We first bound the number of
choices in each ball, then determine the radii for general inner
products.

\subsection*{Separated points in a ball}

Let $H(r)$ bound the upper limiting rate of points at mutual distances
at least $1$ on a sphere of squared radius $r$ in $\R^n$. For $r>1/2$
take $H(r)$ to be the limiting rate of the Delsarte linear programming
bound at maximum cosine $1-1/(2r)$. We recall Salmon's
formula~\cite[Theorem~1.1]{S} in Appendix~\ref{sec:checks}; at $r=1$
it gives $H(1)/\log 2=0.39660\ldots>\alpha$~\cite[Remark~1.4]{S}.
We shall use it at the smaller radii arising in recovery.

For $0<r\le1/2$ put $H(r)=0$. Indeed, the Gram matrix $B$ of the $p$
unit directions from the center has off-diagonal entries in $[-1,0]$.
Hence $\sum_{i\ne j}B_{ij}^2\le-\sum_{i\ne j}B_{ij}\le p$ by positive
semidefiniteness. Cauchy--Schwarz on the nonzero eigenvalues gives
$p^2=(\operatorname{tr}B)^2\le n\operatorname{tr}(B^2)\le2np$.

In passing from spheres to balls we have some freedom to choose the
radius at which we apply the spherical bound. Indeed, given a finite
set in a ball of radius $a$ in $\R^n$ and $0<b\le a$, some ball of
radius $b$ contains at least the fraction
\begin{equation}\label{eq:cap-fraction}
  \frac{\omega_n}{(n+1)\omega_{n+1}}\left(\frac{b}{a}\right)^n
\end{equation}
of the points. Lift the points to the sphere of radius $a$ as in
Section~\ref{sec:first}. For a uniform unit vector $z$ in $\R^{n+1}$,
consider the cap $\langle x,z\rangle\ge\sqrt{a^2-b^2}$ on this sphere.
It projects onto an $n$-ball of radius $b$ in its base hyperplane, so
its area is at least $\omega_n b^n$. Dividing by the area
$(n+1)\omega_{n+1}a^n$ of the sphere gives~\eqref{eq:cap-fraction} as
a lower bound on the probability of capturing each point. Some cap
therefore captures at least this fraction of the points. The cap lies
within distance $b$ of the center of its base, so projecting back to
$\R^n$ proves the claim.

Now suppose the points are at mutual distances at least $1$ and
$a^2=r+o(1)$ for fixed $r>0$. For $0<y<r$ take $b=\sqrt y$.
By~\eqref{eq:cap-fraction} the smaller ball retains at least a fraction
$(y/r)^{n/2+o(n)}$ of the points. Lifting them to a sphere of radius
$\sqrt y$ bounds their upper limiting rate by $H(y)$. Thus the original
set has upper limiting rate at most $H(y)+\half\log(r/y)$. This also
holds for $y=r$ by letting $y\uparrow r$, since $H$ is nondecreasing
in the allowed cosine. Taking the infimum gives the bound
\begin{equation}\label{eq:ball-rate}
  \half\log r+g(r),
  \qquad
  g(r)=\inf_{0<y\le r}\left\{H(y)-\half\log y\right\}.
\end{equation}
The volume terms $\half\log r$ will combine into a single determinant.
Since $g$ is nonincreasing, a lower bound on $r$ will then suffice to
bound $g(r)$ from above.

\subsection*{A unimodular change of variables}

The center $w_i/i$ in Section~\ref{sec:first} has a useful geometric
interpretation. If $y_1,\ldots,y_m$ are orthonormal, then $w_i/i$ is the
orthogonal projection of $y_i$ onto the span of the known vectors
$w_m,y_m,\ldots,y_{i+1}$. Indeed, replacing $w_m$ by $w_i$ gives an
orthogonal basis of the same span.

This suggests using projections for general Gram matrices. We can also
choose which integer linear combinations to recover. Fix a tuple length
$M$ and an $M\times M$ integer matrix $U$ of determinant $\pm1$. For
$(y_1,\ldots,y_M)\in(L-c)^M$, put
\[
  z_i=\sum_{j=1}^M U_{i+1,j}\,y_j
  \qquad(0\le i<M).
\]
We count the possible values of $z_0$ by Lemma~\ref{lem:gaussian-count},
then those of $z_1,\ldots,z_{M-1}$ successively by~\eqref{eq:ball-rate}.
The radii of the successive balls come from Gram--Schmidt
orthogonalization.

\begin{lemma}\label{lem:gram-count}
Suppose $\limsup D(L)\le d$. For each $n$ let $\mathcal T$ be a subset
of $(L-c)^M$ whose tuples satisfy
$(\langle y_i,y_j\rangle)_{i,j=1}^M=s^2G+o(1)$ entrywise, uniformly
over $\mathcal T$. Here $G$ is fixed and positive definite, while $c$
and $0<s\le1$ may vary with $n$. For model vectors
$\bar z_0,\ldots,\bar z_{M-1}$ with Gram matrix $UGU^{\mathsf T}$, let
$X=\norm{\bar z_0}^2$ and let $r_i$ be the squared distance of $\bar z_i$
from the span of its predecessors ($1\le i<M$). Then for every fixed
$q>0$,
\[
  \limsup_{n\to\infty}\frac{1}{n}\log|\mathcal T|
    \le F_q(d)+W_q(X)+\half\log\det G+\sum_{i=1}^{M-1}g(r_i).
\]
\end{lemma}

\begin{proof}
Since $U$ has integer entries, $z_i$ lies in the fixed translate
$L-(\sum_j U_{i+1,j})c$. The Gram matrix of $(z_0,\ldots,z_{M-1})$ is
$s^2UGU^{\mathsf T}+o(1)$, so $\norm{z_0}^2=s^2X+o(1)\le X+o(1)$.
After translating back to $L$ we can apply Lemma~\ref{lem:gaussian-count},
which bounds the upper limiting rate for $z_0$ by
$\half\log X+F_q(d)+W_q(X)$.

For $i>0$, write the orthogonal projection of $\bar z_i$ onto the span
of its predecessors as $\sum_{h=0}^{i-1}\theta_{ih}\bar z_h$. Using the
same coefficients in the actual tuple gives
\[
  \left\|z_i-\sum_{h<i}\theta_{ih}z_h\right\|^2
    =s^2\left\|\bar z_i-\sum_{h<i}\theta_{ih}\bar z_h\right\|^2+o(1)
    =s^2r_i+o(1)\le r_i+o(1),
\]
since each squared norm is a fixed linear combination of Gram entries.
Once $z_0,\ldots,z_{i-1}$ are known, the center of this ball is fixed.
The choices of $z_i$ lie in one lattice translate and hence are separated
by at least $1$. By~\eqref{eq:ball-rate} their upper limiting rate is at
most $\half\log r_i+g(r_i)$, uniformly in the preceding choices.

As $U$ is invertible, multiplying the successive maximum counts bounds
$|\mathcal T|$. The squared Gram--Schmidt lengths satisfy
$X\prod_{i=1}^{M-1}r_i=\det(UGU^{\mathsf T})=\det G$, so the volume
terms add to $\half\log\det G$.
\end{proof}

In the example of Section~\ref{sec:first}, $G=I_m$ and
$(z_0,\ldots,z_{m-1})=(w_m,y_m,\ldots,y_2)$. Thus $X=m$ and the
successive squared radii $(m-1)/m,\ldots,1/2$ have product $1/m$.

\section{Choosing summands in spherical caps}\label{sec:choice}

To produce many tuples with prescribed inner products, we choose points
in groups. Within each group we want the pairwise cosines to be close to
a common positive value. Points in different groups should be nearly
orthogonal.

Recall the set $Y\subset L-c$ constructed in Section~\ref{sec:first}
before we assumed $P=0$. We have $|Y|=e^{n(\beta+o(1))}$,
$\norm{y}=s+o(1)$ on $Y$ with $1/2\le s\le1$, and~\eqref{eq:slab}
holds with $\eta=n^{-1/8}$.

\subsection*{Choosing one group}

We restrict the directions of $m$ points to a spherical cap of angular
radius $\arccos\sqrt u$. Write $\mathbf{1}$ for a column of ones. For
$m\ge2$, $0<u<1/2$ and $1+(m-1)t>mu$, put
\[
  G_m(t)=(1-t)I_m+t\mathbf{1}\mathbf{1}^{\mathsf T},
  \qquad
  \ell_{m,u}(t)=\frac{m}{2}\log(1-u)
    -\half\log\left(1-\frac{mu}{1+(m-1)t}\right).
\]
Thus $G_m(t)$ has diagonal $1$ and off-diagonal entries $t$. The terms
in $\ell_{m,u}(t)$ come from the probabilities of a random cap capturing
one direction and a whole tuple, respectively.

Blinovsky~\cite{Bli} used Ramsey's theorem to find nearly equidistant
points in a spherical code. Zhang and
Vatedka~\cite[Lemma~35 and proof of Theorem~33]{ZV} do so in a spherical
cap. We need many such tuples, with the same limiting cosine $t$ for all
choices of the preceding directions.

\begin{lemma}\label{lem:cap-tuples}
Fix $m\ge2$, $0<u<1/2$ with $\beta+\half\log(1-u)>0$, and an integer
$b\ge0$. Along a subsequence there is a $t\in[u,1/2]$ with the following
property. After imposing at most $b$ conditions
$|\langle y,z\rangle|\le\eta$ with $\norm{z}=1$ on the points of $Y$,
there remain at least
\[
  \exp\Bigl(n\bigl(m\beta+\ell_{m,u}(t)-o(1)\bigr)\Bigr)
\]
ordered $m$-tuples of distinct points with Gram matrix $s^2G_m(t)+o(1)$.
The same $t$ works for all choices of the conditions, and both error
terms are uniform in these choices.
\end{lemma}

\begin{proof}
We first count tuples in an arbitrary subset $Y'\subseteq Y$ with
$|Y'|\ge|Y|/2$. This freedom will let us choose $t$ uniformly. Fix
$\eps>0$ with $(m-1)\eps<1-u$ and partition $[-1,1]$ into finitely many
intervals of length at most $\eps$. Color each pair of points by the
interval containing the cosine of their angle. For a unit vector $z$,
let $Z=Z(z)$ count the $y\in Y'$ with
$\langle y/\norm{y},z\rangle\ge\sqrt u$. We say that the cap with axis
$z$ captures these points.

Choose an integer $a\ge m$ with $1/(a-1)<\eps$. By Ramsey's theorem there
is a $B$, depending only on $a$ and the number of colors, such that any
$B$ points in the cap contain $a$ points with all pairs of one color.
The average of their unit directions has inner product at least $\sqrt u$
with $z$, hence squared norm at least $u$. Expanding this squared norm
shows that the mean pairwise cosine is at least $(au-1)/(a-1)>u-\eps$.
Thus the right endpoint $h$ of their common interval satisfies
$h\ge u-\eps$.

If $Z\ge B$, every $B$-subset of the captured points thus contains a
monochromatic $m$-subset with $h\ge u-\eps$. Each such $m$-subset lies
in $\binom{Z-m}{B-m}$ of the $B$-subsets, so there are at least
$\binom{Z}{B}/\binom{Z-m}{B-m}=\binom{Z}{m}/\binom{B}{m}\ge(Z/B)^m$
such $m$-subsets. The constant $B^{-m}$ has no effect on the rate.

Now choose $z$ uniformly on the unit sphere. The probability of capturing
a fixed direction is $(1-u)^{n/2+o(n)}$, since the first coordinate of
a uniform point on the unit sphere has density proportional to
$(1-x^2)^{(n-3)/2}$. Consequently
\[
  \mathbb{E}Z
    =\exp\Bigl(n\bigl(\beta+\half\log(1-u)+o(1)\bigr)\Bigr)
\]
is exponentially large. Now $\mathbb{E}[Z^m]\ge(\mathbb{E}Z)^m$, and
$Z<B$ contributes only a bounded amount. Since the number of colors is
fixed, for some color with $h\ge u-\eps$ the expected number of captured
$m$-subsets of that color is at least a constant times $(\mathbb{E}Z)^m$.

To pass from this expectation to a count in $Y'$, fix an $m$-subset $S$
of that color. Put $v_S=\sum_{y\in S}y/\norm{y}$. The cosine bound gives
$\norm{v_S}^2\le m\bigl(1+(m-1)h\bigr)$. If the cap captures $S$, then
$\langle v_S,z\rangle\ge m\sqrt u$, so
$\langle v_S/\norm{v_S},z\rangle\ge\sqrt{mu/(1+(m-1)h)}$.
The cap estimate used for $\mathbb{E}Z$ therefore bounds the probability
of capturing $S$ by
\[
  \left(1-\frac{mu}{1+(m-1)h}\right)^{n/2+o(n)}.
\]
The base is positive since $1+(m-1)h-mu\ge1-u-(m-1)\eps>0$.
Dividing the expected count by this probability bound gives at least
$\exp\bigl(n(m\beta+\ell_{m,u}(h)-o(1))\bigr)$ subsets of this color in
$Y'$. Each gives $m!$ ordered tuples.

For fixed $\eps$ the error is uniform in $Y'$ since $|Y|/2\le|Y'|\le|Y|$
and the partition is fixed. The color, however, may depend on $Y'$.
Suppose that for each color with $h\ge u-\eps$ we could impose at most
$b$ conditions on $Y$ that reduced its count below the bound just
obtained. Impose all these conditions at once. Since the number of
colors is fixed, \eqref{eq:slab} leaves at least $|Y|/2$ points. Taking
these points as $Y'$ gives a contradiction. Thus one color works for
every choice of at most $b$ conditions.

Now let $\eps\downarrow0$, choosing successively larger ranks so that the
uniform error in the rate is at most $\eps$. Pass to a subsequence on
which the chosen endpoints $h$ converge to $t$. We have $t\ge u$, and
separation bounds the cosines by $1-1/(2s^2)+o(1)\le1/2+o(1)$, so
$t\le1/2$. All the selected cosines lie within $\eps$ of $h$, and
$\norm{y}^2=s^2+o(1)$ gives the asserted Gram matrices.
\end{proof}

\subsection*{The cost of restricting to a cap}

A group of $m$ points contributes $m\beta+\ell_{m,u}(t)$ to the lower
bound from Lemma~\ref{lem:cap-tuples}. If the group is nearly orthogonal
to the others, it contributes $\half\log\det G_m(t)$ to the determinant
term in Lemma~\ref{lem:gram-count}. Subtracting $\ell_{m,u}(t)$ leaves
\begin{align*}
  L_{m,u}(t)
    &=\half\log\det G_m(t)-\ell_{m,u}(t)\\
    &=\half\log\frac{(1-t)^{m-1}\bigl(1+(m-1)t-mu\bigr)}{(1-u)^m}.
\end{align*}
Indeed, $G_m(t)$ has eigenvalue $1+(m-1)t$ on $\mathbf{1}$ and $1-t$ on
its orthogonal complement. Differentiation shows that $L_{m,u}(t)$
decreases on $[u,1/2]$. Since $L_{m,u}(u)=0$, the decrease in the
determinant offsets the cost of the cap restriction for every $t$
supplied by Lemma~\ref{lem:cap-tuples}.

\subsection*{Choosing the groups of summands}

We take $z_0$ in Lemma~\ref{lem:gram-count} to be a signed sum. A group
of $m$ points with positive pairwise inner products gives a long sum with
small recovery radii. Each of $j$ nearly orthogonal points adds $1$ to
the squared length of the sum in the model. Finally, taking differences
within two further pairs keeps the last three squared recovery radii at
most $3/4$.

It suffices for both theorems to consider sequences with
$\beta/\log 2\ge0.38550$. Put $u_*=0.314$, so that
$\beta+\half\log(1-u_*)>0$. Fix $0<u\le u_*$ and integers $j\ge0$,
$m\ge2$, and put $M=4+j+m$. We form a family $\mathcal T$ of ordered
tuples by choosing $M$ points of $Y$ in the order
\[
  (x_1,y_1),\quad (x_2,y_2),\quad b_1,\ldots,b_j,\quad
  (a_1,\ldots,a_m).
\]
Each pair forms a group, each $b_i$ stands alone, and the $a_i$ form
the last group. If $j=0$ we omit the $b_i$ and their identity block
$I_j$. For each new point $y$ require $|\langle y,z\rangle|\le\eta$ for
the unit direction $z$ of each point in an earlier group. There are at
most $M$ such conditions.

Apply Lemma~\ref{lem:cap-tuples} once with parameters $(2,u_*,M)$. The
same limiting cosine $v\in[u_*,1/2]$ works for both pairs, since we can
use the count first without conditions and then with near orthogonality
to the two points of the first pair. Each $b_i$ has
$\bigl(1-o(1)\bigr)|Y|$ choices by~\eqref{eq:slab}. Since $u\le u_*$,
we also have $\beta+\half\log(1-u)>0$. On a further subsequence
Lemma~\ref{lem:cap-tuples} with $(m,u,M)$ gives the $a_i$ a common
limiting cosine $t\in[u,1/2]$, uniformly in the earlier choices.

By near orthogonality between groups the Gram matrices are $s^2G+o(1)$,
where $G=G_2(v)\oplus G_2(v)\oplus I_j\oplus G_m(t)$ is positive
definite by the eigenvalues above. Multiplying the counts gives
\begin{equation}\label{eq:tuple-lower-bound}
  \liminf_{n\to\infty}\frac{1}{n}\log|\mathcal T|
    \ge M\beta+2\ell_{2,u_*}(v)+\ell_{m,u}(t).
\end{equation}

\subsection*{Recovering the tuple from a signed sum}

For each tuple in $\mathcal T$, put
\[
  w=p_1+p_2+\sum_{\ell=1}^j b_\ell+\sum_{i=1}^m a_i,
  \qquad
  p_i=x_i-y_i\quad(i=1,2).
\]
Once we have recovered the $a_i$ and $b_\ell$, we know $p_1+p_2$. In
the model the differences $p_1,p_2$ are orthogonal and of equal length,
so projecting $p_1$ off their sum halves its squared length. Knowing
$p_i$ then confines $x_i$ to the intersection of the unit balls about
$0$ and $p_i$.

Accordingly, we choose $U$ in Lemma~\ref{lem:gram-count} so that
\[
  (z_0,\ldots,z_{M-1})
    =(w,a_1,\ldots,a_m,b_j,\ldots,b_1,p_1,x_1,x_2).
\]
This is unimodular since $p_2=w-p_1-\sum b_\ell-\sum a_i$ and
$y_i=x_i-p_i$.

\subsection*{The successive squared radii}

In the model with Gram matrix $G$, write $R$, $A$ and $X=X(v,t)$ for
the squared lengths of $p_1+p_2$, $p_1+p_2+\sum_{\ell=1}^j b_\ell$
and $w$. By orthogonality between groups,
\[
  R=4(1-v),\qquad A=R+j,\qquad X=A+m\bigl(1+(m-1)t\bigr).
\]
Let $\mathcal R=\mathcal R(v,t)$ be the list of squared recovery radii
$r_1,\ldots,r_{M-1}$ of Lemma~\ref{lem:gram-count}, with repetitions.
For $a_{i+1}$ we project off $a_1,\ldots,a_i$ first, then off the
component of $w$ orthogonal to them. After the first projection the
$k=m-i$ residuals of $a_{i+1},\ldots,a_m$ have Gram matrix
\[
  (1-t)I_k+\frac{t(1-t)}{1+(i-1)t}\mathbf{1}\mathbf{1}^{\mathsf T}.
\]
Indeed, for $i>0$ the projection of $a_h$ ($h>i$) onto
$\operatorname{span}(a_1,\ldots,a_i)$ is
$t(a_1+\cdots+a_i)/\bigl(1+(i-1)t\bigr)$, as one sees by taking inner
products. Write $\sigma_i=1-t+kt(1-t)/\bigl(1+(i-1)t\bigr)$ for the
common row sum of this matrix. The residual of $w$ is the sum of the
$k$ residuals and an orthogonal vector of squared length $A$. It has
squared length $A+k\sigma_i$ and inner product $\sigma_i$ with each of
the $k$ residuals. Projecting off the residual of $w$ subtracts
$\sigma_i^2/(A+k\sigma_i)$ from each diagonal entry. Thus the squared
radius for $a_{i+1}$ is
\begin{equation}\label{eq:recovery-radii}
  1-t+\frac{t(1-t)}{1+(i-1)t}-\frac{\sigma_i^2}{A+k\sigma_i}
    =(1-t)\frac{k-1}{k}+\frac{A\sigma_i}{k(A+k\sigma_i)}
    \quad(0\le i<m).
\end{equation}

When we reach $b_{i+1}$, subtracting the $a_h$ and the known $b_\ell$
from $w$ leaves $p_1+p_2+b_1+\cdots+b_{i+1}$. This vector has squared
length $R+i+1$ and inner product $1$ with $b_{i+1}$. Thus the squared
radius is $1-1/(R+i+1)=(R+i)/(R+i+1)$ for $i=j-1,\ldots,0$.

Finally, $p_1$ and $p_2$ are orthogonal of squared length $2(1-v)$.
Projecting $p_1$ off $p_1+p_2$ halves its squared length. Both
differences are now known, and projecting $x_i$ off $p_i$ leaves
$(x_i+y_i)/2$. Thus the last three squared radii are
$1-v,(1+v)/2,(1+v)/2$, all at most $3/4$ since $u_*\le v\le1/2$.

\subsection*{Comparing the two counts}

Suppose $\limsup D(L)\le d$. Apply Lemma~\ref{lem:gram-count} to the
tuples counted in~\eqref{eq:tuple-lower-bound} along the same
subsequence. Subtracting the three $\ell$ terms
in~\eqref{eq:tuple-lower-bound} from $\half\log\det G$ leaves
$2L_{2,u_*}(v)+L_{m,u}(t)$. The limit $\beta$ and the bound $d$ persist
on the subsequence, but we know only the ranges of $v,t$. Taking the
supremum over both gives, for every $q>0$,
\begin{equation}\label{eq:comparison}
  M\beta\le F_q(d)+
    \sup_{\substack{u_*\le v\le1/2\\u\le t\le1/2}}
    \left\{
      W_q(X)+2L_{2,u_*}(v)+L_{m,u}(t)+\sum_{r\in\mathcal R}g(r)
    \right\}.
\end{equation}

\section{The kissing exponent and the density of a section}\label{sec:proofs}

For Theorem~\ref{thm:main} we use~\eqref{eq:covolume-limit}
and~\eqref{eq:comparison} to bound the growth of $N(L)$ in terms of $P$.
For Theorem~\ref{thm:local} we show that in sufficiently large rank,
$D(L)>0.0838$ whenever a ball of radius $\lambda(L)$ contains at least
$2^{0.395598n}$ points of $L$.

Only $F_q(d)$ in~\eqref{eq:comparison} depends on $d$. For each row of
Table~\ref{tab:parameters}, \texttt{kissing\_bounds.py} certifies that
the supremum in~\eqref{eq:comparison} is strictly less than $C$
(Appendix~\ref{sec:checks}). The last column counts the rectangles used
to cover the range of $(v,t)$. Thus for $M=4+j+m$ and any sequence with
$n^{-1}\log N(L)\to\beta$,
\begin{equation}\label{eq:parameter-bound}
  \frac{\beta}{\log 2}<\frac{F_q(d)+C}{M\log 2}
  \quad\text{whenever}\quad
  \limsup D(L)\le d,\quad \beta/\log 2\ge0.38550.
\end{equation}

\begin{table}[tbp]
  \centering
  \caption{Parameters and bounds for~\eqref{eq:comparison}}
  \label{tab:parameters}
  \begin{tabular}{@{}rrrrrrr@{}}
		\toprule
		$j$ & $m$ & $u$ & $q$ & $M$ & $C$ & Rectangles\\
		\midrule
		$3$ & $26$ & $0.034$ & $56$ & $33$ & $8.86514$ & $3{,}563$\\
		$0$ & $15$ & $0.125$ & $54$ & $19$ & $5.0507$ & $1{,}719$\\
		$0$ & $16$ & $0.107$ & $53$ & $20$ & $5.3175$ & $1{,}261$\\
		\bottomrule
	\end{tabular}
\end{table}

If $\limsup D(L)\le0.0838$ and $\beta/\log 2\ge0.38550$, then taking
$d=0.0838$ in~\eqref{eq:parameter-bound} with the first row of
Table~\ref{tab:parameters} gives
\begin{equation}\label{eq:threshold}
  \frac{\beta}{\log 2}
    <\frac{F_{56}(0.0838)+8.86514}{33\log 2}
    <0.395597403<0.395598.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since $\kappa\le\nu$ and $P\ge0$, it suffices to bound $\nu$ when
$\nu\ge0.38550$. Choose a sequence attaining $\nu$, so $\beta=\nu\log 2$.
By~\eqref{eq:covolume-limit} we may take $d=d_0\,2^{2P}$
in~\eqref{eq:parameter-bound}. If $\nu\ge0.395598$ and $d\le0.0838$,
then $\limsup D(L)\le0.0838$ and~\eqref{eq:threshold} gives a
contradiction. Thus $\nu\ge0.395598$ implies $d>0.0838$, whence
$P>\half\log_2(0.0838/d_0)=0.2586426122\ldots$.

For the linear bound we use the second, third, and first rows of
Table~\ref{tab:parameters} on $[d_0,0.062]$, $[0.062,0.076]$, and
$[0.076,\infty)$, respectively. On each interval we claim
\begin{equation}\label{eq:affine-bound}
  \frac{F_q(d)+C}{M\log 2}
    <0.38550+\frac{1}{46}\log_2(d/d_0).
\end{equation}
With $z=\pi qd/e$, the derivative of $F_q(d)$ with respect to $\log d$
is $1/2-z/(e^z-1)$. This is increasing, so the left side
of~\eqref{eq:affine-bound} is convex in $\log d$ and the right side is
affine. On each bounded interval it suffices to check both endpoints. On
the last interval $M=33>23$, so the slope of the left side is less than
$1/(2M\log 2)<1/(46\log 2)$ and only the left endpoint needs checking.
The script checks these five endpoint inequalities. Taking $d=d_0\,2^{2P}$
in~\eqref{eq:parameter-bound} and~\eqref{eq:affine-bound} gives
\begin{equation}\label{eq:translated-count}
  \kappa\le\nu<0.38550+P/23.
  \qedhere
\end{equation}
\end{proof}

Taking $\kappa=\alpha>0.395598$ and $P=0$ in turn gives
Corollary~\ref{cor:incompatibility}.

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Since $N(L)\ge1+\tau(L)$, the kissing number hypothesis of
Theorem~\ref{thm:local} implies
\begin{equation}\label{eq:local-hypothesis}
  \liminf_{n\to\infty}\frac{1}{n}\log_2 N(L)\ge0.395598;
\end{equation}
it therefore suffices to find the required section eventually along
every sequence of lattices $L$ of ranks $n\to\infty$ satisfying this
inequality.

We claim that $D(L)>0.0838$ for all sufficiently large $n$. Otherwise,
since $N(L)\le3^n$, we could pass to a subsequence with $D(L)\le0.0838$
and $n^{-1}\log N(L)\to\beta\ge0.395598\log 2$,
contradicting~\eqref{eq:threshold}.

Let $K$ be a section of rank $k$ realizing $D(L)$. If $k$ stayed bounded
along a subsequence, \eqref{eq:section-covolume} would give $D(L)\to0$
there. Thus $k\to\infty$, and~\eqref{eq:stirling} and the Fourier bound
$P\le\alpha$ give
\[
  0.0838<D(L)\le\frac{k}{n}d(K),
  \qquad
  d(K)\le d_0\,2^{2\alpha}+o(1)=1/\pi^2+o(1).
\]
It follows that $k/n\ge0.0838\pi^2-o(1)>0.82707$ eventually. Also
$d(K)>0.0838$, so by~\eqref{eq:stirling},
\[
  \frac{1}{k}\log_2\!\bigl(2^k\Delta(K)\bigr)
    \ge\half\log_2(0.0838/d_0)-o(1)>0.25864
\]
for all large $n$. Thus the same section $K$ has both $k>0.82707n$
and $\Delta(K)>2^{-0.74136k}$.
\end{proof}

\section{Larger balls and the shortest vector problem}\label{sec:svp}

The application to the shortest vector problem requires a count at every
radius at least $\lambda(L)$. Let $N_r(L)$ be the largest number of
lattice points in a closed ball of radius $r\lambda(L)$, so $N_1(L)=N(L)$.
Scaling to minimum $1$ and taking $a=r$, $b=1$ in~\eqref{eq:cap-fraction}
gives, uniformly for $r\ge1$,
\begin{equation}\label{eq:all-radii}
  \frac{N_r(L)}{r^n}
    \le\frac{(n+1)\omega_{n+1}}{\omega_n}\,N(L)
    =O(\sqrt n)\,N(L).
\end{equation}
Since $r=1$ is allowed, replacing $N(L)$ by
$\sup_{r\ge1}\{r^{-n}N_r(L)\}$ changes the rate by at most
$O\bigl((\log n)/n\bigr)$. This preserves $\nu$ and the $\liminf$
hypothesis~\eqref{eq:local-hypothesis}.

Cohn and Zhao~\cite[Proposition~2.1, (2.2)]{CZ} average over balls and
project packing centers radially to a spherical code. At angle $\pi/3$
this bounds $2^n$ times the packing density by the unrestricted kissing
number. The projected points need not be lattice vectors. Hhan, Kim,
Kim, and Laarhoven~\cite[Lemmas~2.1 and~9.3]{HKKL} use caps on
successive shells to estimate point counts via spherical codes.
In~\eqref{eq:all-radii} we retain the unit-ball count of the \emph{same
lattice}, so the dependence on $P$ carries over to all radii.

\subsection*{The centered count}

Given a basis of $L$, the exact shortest vector problem asks for a nonzero
vector of length $\lambda(L)$ in $L$. Aggarwal, Chen, Kumar, and
Shen~\cite[p.~241, (1)]{ACKS} use the parameter
\[
  \gamma(L)=\sup_{r\ge1}
    \left[r^{-n}\big|\{x\in L:0<\norm{x}\le r\lambda(L)\}\big|\right].
\]
The expression in brackets equals $\tau(L)$ at $r=1$ and tends to
$2^n\Delta(L)$ as $r\to\infty$. Hhan, Kim, Kim, and
Laarhoven~\cite[Proposition~1.1]{HKKL} prove that
$\gamma(L)\le2^{(\alpha+o(1))n}$ uniformly in $L$.

The centered count is at most $N_r(L)$. Since~\eqref{eq:all-radii} holds
even for $r$ growing with $n$, we have $\gamma(L)=O(\sqrt n)N(L)$.
Thus by~\eqref{eq:translated-count}, we have
\[
  \limsup_{n\to\infty}
    \frac{1}{n}\log_2\!\left(\sup_{\rk L=n}\gamma(L)\right)
    \le\nu<0.38550+P/23.
\]

\begin{corollary}\label{cor:svp}
If $P=0$, a randomized classical algorithm solves the exact shortest
vector problem (SVP) with success probability at least $2/3$ in time
$2^{0.40121n+o(n)}$ and space $2^{0.25630n+o(n)}$, up to polynomial
factors in the input length.
\end{corollary}

\begin{proof}
Hhan, Kim, Kim, and Laarhoven~\cite[Theorem~1.5, (1.6)--(1.7)]{HKKL}
give a time--space tradeoff whenever $\gamma(L)\le2^{bn+o(n)}$
uniformly in $L$, with $\half\log_2(4/3)\le b\le1/2$. Here $b$ is
their $\beta$. Put $u=2^{2b-2}$. At the largest allowed space exponent
$\half\log_2(1+u)$, the time exponent is $-\half\log_2(1-u)$. For $P=0$
the preceding bound allows us to take $b=0.38550$, giving time and space
exponents $0.40120951\ldots$ and $0.25629703\ldots$, respectively.
\end{proof}

\appendix

\section{Verification of the constants}\label{sec:checks}

The inputs for each row of Table~\ref{tab:parameters} are $j,m,u,q$ and
the proposed bound $C$. The script \texttt{kissing\_bounds.py} computes
$M=4+j+m$ and bounds the expression in braces in~\eqref{eq:comparison}
on $[u_*,1/2]\times[u,1/2]$. Whenever its upper bound on a rectangle is
at least $C$, it bisects the rectangle and tests both halves. The last
column counts the rectangles in the final partition. The largest of
their upper bounds is strictly less than $C$.

Run \verb|python3 kissing_bounds.py| for the margin in each row ($C$ minus
the largest upper bound). Add \verb|--table| to print the \LaTeX{} for
Table~\ref{tab:parameters} after all checks pass.

\subsection*{Bounding the supremum on a rectangle}

On each rectangle the decreasing functions $L_{2,u_*}(v)$ and
$L_{m,u}(t)$ are largest at their left endpoints. The extrema of
$X=4(1-v)+j+m\bigl(1+(m-1)t\bigr)$ occur at opposite corners. By
convexity, one of these two corners maximizes $W_q(X)$.

For each squared radius $r$ in $\mathcal R(v,t)$, round its minimum on
the rectangle down to a multiple $y$ of $1/40000$. The script checks
$0<y\le r$, so~\eqref{eq:ball-rate} gives
$g(r)\le H(y)-\half\log y$ throughout the rectangle.

For $a_{i+1}$ use $k=m-i$ and the row sum $\sigma_i$ as
in~\eqref{eq:recovery-radii}. The minimum occurs at the largest $v$ and
$t$. Indeed, the squared radius increases with $A=4(1-v)+j$, and its
derivative with respect to $t$, multiplied by $k$, is
\[
  1-k+\frac{A^2\sigma_i'}{(A+k\sigma_i)^2}\le0,
  \qquad
  \sigma_i'=-1+k\frac{1-2t-(i-1)t^2}{\bigl(1+(i-1)t\bigr)^2}
    \le k-1.
\]
The bound $\sigma_i'\le k-1$ follows from
\[
  \bigl(1+(i-1)t\bigr)^2-\bigl(1-2t-(i-1)t^2\bigr)
    =it\bigl(2+(i-1)t\bigr)\ge0.
\]
The sign of the radius derivative now follows from
$0<A^2/(A+k\sigma_i)^2\le1$ and $k-1\ge0$. For the remaining radii,
the formulas following~\eqref{eq:recovery-radii} give the minimum at
the largest $v$ for the $b_\ell$ and $p_1$, and at the smallest $v$ for
$x_1,x_2$.

\subsection*{Evaluating the spherical bound}

For $y\le1/2$ we use $H(y)=0$. Write $K,E$ for the complete elliptic
integrals of the first and second kinds at modulus $0<\xi<1$, and $K',E'$
for their values at $\sqrt{1-\xi^2}$. For $y>1/2$,
Salmon~\cite[(1.2), Theorem~1.1]{S} gives
\[
  H(y)=\half\bigl(1+\log(K/\pi)\bigr)+\tfrac{1}{4}\log\xi
    +\frac{K\bigl((1+\xi^2)K'-2E'\bigr)}{2\pi}
  \quad\text{when}\quad
  1-\frac{1}{2y}=\frac{K-E}{\xi K}.
\]
It suffices to choose a rational $\xi$ for which
$(K-E)/(\xi K)\ge1-1/(2y)$. The script verifies that a lower bound on
$(K-E)/(\xi K)$ is at least $1-1/(2y)$ before using the formula. Since
the spherical bound is nondecreasing in the allowed cosine, an upper
bound on the resulting rate is an upper bound on $H(y)$.

We enclose the elliptic integrals using Gauss's arithmetic--geometric
mean formulas~\cite[(19.8.5)--(19.8.6)]{DLMF}. Starting with $A_0=1$
and $B_0=\sqrt{1-\xi^2}$, set $A_{i+1}=(A_i+B_i)/2$,
$B_{i+1}=\sqrt{A_iB_i}$, and $C_i=(A_i-B_i)/2$. In this notation,
\[
  \frac{\pi}{2K}\in[B_9,A_9],
  \qquad
  1-\frac{E}{K}=\frac{\xi^2}{2}+\sum_{i=0}^\infty 2^i C_i^2.
\]
The tail from $i=9$ is at most $2^{10}C_9^2$ since $C_{i+1}\le C_i/2$.

The script also checks the bound with thirty-five summands in
Section~\ref{sec:first}, the threshold~\eqref{eq:threshold}, the five
endpoint comparisons in~\eqref{eq:affine-bound}, and the density, rank,
and SVP exponents. The subdivision uses exact rational endpoints. All
analytic estimates use intervals rounded outwards to multiples of
$10^{-24}$.

\section*{Acknowledgments}

This work was conducted while I was visiting the Technological
Innovation, Entrepreneurship, and Strategic Management (TIES) Group at
the MIT Sloan School of Management; I greatly appreciate their
hospitality.

\section*{Use of generative AI}

I used LLMs to assist with exploration, computations, coding, analysis,
and synthesis in the preparation of this article, principally GPT-6.3
Astra, Claude Opus 5.5, and Gemini 4 Neon (all accessed in part via Poe
with the support of Quora, where I am an advisor). In particular, GPT-6.3
Astra assembled and orchestrated the components of the quantitative
refinement. The choice of problem, high-level methods, and the final
written form are my own; and of course any errors remain my
responsibility.

\end{document}